\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Hadamard orders in short intervals},
  pdfauthor={Alexander Kolpakov},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\PP}{\mathcal P}
\title{Hadamard orders in short intervals}
\author{Alexander Kolpakov}
\date{4 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For every sufficiently large $x$, the interval $(x,x+2^{C3^{\log^*x}}]$
contains the order of a real Hadamard matrix. Here $C$ is absolute and
$\log^*x$ counts the base-two logarithms needed to reach two or less.
The interval length grows more slowly than every fixed iterated
logarithm of $x$. We prove that every positive odd integer $q$ is
the odd part of a Hadamard order $2^e q$ with $e\le C'3^{\log^*q}$.
The proof uses a theorem of Drappeau and Shao on sums of three integers
with small prime factors. Multiplying polynomial matrices for these
factors introduces extra powers of two in their length. We recover
the prescribed length by matching its low binary digits.
\end{abstract}

\section{How much doubling suffices?}

A real Hadamard matrix of order $n$ is an $n$-by-$n$ matrix with entries
$1$ and $-1$ whose rows are pairwise orthogonal. Equivalently,
$HH^{\mathsf T}=nI_n$. How far above a given real number $x$ must one
go to find a Hadamard order? We approach this question by fixing the
odd part of the order. Given one such matrix, its tensor product with
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ gives one
of twice the order. For odd $q$, write $\tau(q)$ for the least
nonnegative integer $e$ for which there is a Hadamard matrix of order
$2^e q$, with $\tau(q)=\infty$ if no such matrix exists. For $n>2$,
make the first row all ones by changing column
signs. The second row splits the columns into equal halves. Orthogonality
to both rows forces the third row to have equally many signs of each
kind in each half, so $4\mid n$. The Hadamard conjecture would therefore
give $\tau(q)=2$ for every odd $q>1$.

Livinskyi~\cite{Livinskyi} constructs Hadamard matrices from
complementary sign sequences. Du and Jiang~\cite{DuJiang} use
sets of complementary sequences to obtain the explicit exponent
$6\lfloor(\log_2 q)/40\rfloor+10$. Mark~\cite{Mark} represents an integer
as a sum of lengths of binary Golay pairs, whose autocorrelations cancel
at every nonzero shift. He obtains $\tau(q)=O(\log q/\log\log q)$
and bounds the gap to the next Hadamard order above $x$ by
$\exp(O(\log x/\log\log x))$.
Our building blocks are square polynomial matrices. Their width gives
the power of two in the final order, and their length gives the other
factor. We can multiply many blocks at the same width.

All logarithms are to base two unless stated otherwise. Write
$\log^{(r)}x$ for the $r$-fold iterated logarithm, and $\log^* x$
for the least $r\ge0$ with $\log^{(r)} x\le2$.

\begin{theorem}\label{thm:orders}
There is an absolute constant $C$ such that, for every positive odd
integer $q$,
\[
                           \tau(q)\le C\,3^{\log^*q}.
\]
Every integer exponent at least $\tau(q)$ gives a Hadamard order
with odd part $q$.
\end{theorem}

\begin{samepage}
\begin{corollary}\label{cor:gap}
For an absolute constant $C_1$ and every sufficiently large real $x$
there is a Hadamard order $h$ with
\[
                         0<h-x\le 2^{C_1 3^{\log^*x}} .
\]
In particular, for every fixed integer $r\ge1$ and every $\epsilon>0$,
one may take $h-x\le(\log^{(r)}x)^\epsilon$ for all sufficiently large $x$.
\end{corollary}
\end{samepage}

\begin{proof}
Take $E=\lceil C3^{\log^*x}\rceil$ and $u=\lfloor x/2^E\rfloor+1$.
Write $u=2^vq$ with $q$ odd. For large $x$ we have $q\le x$, hence
$\tau(q)\le E$. Doubling gives a matrix of order $2^{E+v}q=2^E u$,
the first multiple of $2^E$ above $x$.

To compare this gap with iterated logarithms, first note that
$3^{\log^*y}=o(y)$ as $y\to\infty$. Indeed $\log^*y\le
2+\log\log y$ for large $y$, so $3^{\log^*y}=O((\log y)^{\log 3})$.
For fixed $r$, put $y=\log^{(r+1)}x$. Eventually $\log^*x=r+1+\log^*y$.
It follows that $E=o(\log^{(r+1)}x)$, as required.
\end{proof}

\begin{corollary}\label{cor:count}
Let $\mathcal H$ be the set of real Hadamard orders. There is an
absolute constant $C_2$ such that for each fixed $c>1$ and all
sufficiently large $x$,
\[
            \#\bigl(\mathcal H\cap[x,cx]\bigr)
                        \ge \frac{x}{2^{C_2 3^{\log^* x}}}.
\]
\end{corollary}

\begin{proof}
Use $E=\lceil C3^{\log^*(cx)}\rceil$ for every odd part through $cx$.
Every multiple of $2^E$ in $[x,cx]$ is a Hadamard order, and there
are at least $(c-1)x/2^E-1$ such multiples. For fixed $c$ we have
$cx\le2^x$ eventually, so $\log^*(cx)\le 1+\log^*x$.
Taking, for instance, $C_2=3C+3$ absorbs the fixed factor $c-1$
once $x$ is sufficiently large in terms of $c$.
\end{proof}

De~Launey and Gordon used Ford's theorem to bound the number of Hadamard
orders through $x$ from below~\cite{Ford,DG}. For a fixed Hadamard seed,
our earlier paper counted $x/(\log x)^{1+o(1)}$ distinct orders in
$[x,cx]$ arising from products of shifted primes~\cite[Theorem~4.5]{Orders}.
Corollary~\ref{cor:count} gives a larger lower bound for all Hadamard
orders in the same interval. The earlier theorem also identifies the
seed and the prime factors that produce its orders.

The polynomial matrices we use will be called packets. A packet of
length $q$ and width $2^w$ gives a Hadamard matrix of order $2^w q$.
At a common width, packets of lengths $a$ and $b$ multiply to a packet
of length $2ab$. This accounts for the main difficulty in using the
three-summand theorem. The sum of the integers is exact, yet the
packet built from their prime factors may have length $2^f q$.

The other construction places a packet of length $b$ between two
pieces of length $a$, giving length $2a+b$. To use it, choose $b<q$
with the same last $R$ binary digits as $q$. Then $q-b=2^R M$ for
some integer $M$. The length we need on either side is $2^{R-1}M$,
so up to $R-1$ extra doublings in the packet for $M$ are harmless.
The proof below makes this choice while keeping the width small.
We then ask two further questions. How much doubling suffices if the
matrix must be symmetric? Can we choose an order in the same short
interval that admits many inequivalent matrices?

\section{Two operations on polynomial matrices}

For a real polynomial matrix write $V^*(z)=V(z^{-1})^{\mathsf T}$.
Fix a power of two $k\ge2$ and divide the $k$ indices into two equal
colour classes, used on both axes. We say that $V(z)=\sum_{i=0}^{a-1}
V_i z^i$ is a \emph{packet} of length $a$ and width $k$ if
$V^*V=2aI_k$ and each coefficient has the following form. In every
row there is one sign in a column of each colour, and in every column
there is one sign in a row of each colour. All other entries are zero.
Comparing coefficients in $V^*V$ gives
\[
 \sum_i V_i^{\mathsf T}V_i=2aI_k,\qquad
 \sum_{i=0}^{a-1-t} V_i^{\mathsf T}V_{i+t}=0\quad(1\le t<a).
\]
Thus one polynomial identity expresses orthogonality at every shift.
Squareness gives $VV^*=2aI_k$ as well, by inversion over
$\mathbb R(z)$. Let $\PP_k$ be the set of lengths at width $k$.
Polynomial matrix products with diagonal delays also occur in the
construction of complete complementary codes~\cite{Wang}.

The two-by-two Hadamard matrix is a packet of length one. Direct sums
of copies of a packet raise its width to any larger power of two.
Simultaneously permuting rows and columns lets us match any prescribed
balanced colouring $\chi$, whose values we denote by $0$ and $1$.

\begin{lemma}\label{lem:operations}
If $a,b\in\PP_k$, then $2ab\in\PP_k$. If $a\in\PP_k$ and
$b\in\PP_l$, then $2a+b\in\PP_{2kl}$.
\end{lemma}

\begin{proof}
For the first assertion take packets $A,B$ with common colouring
$\chi$. Form
\[
       A(z^{2b})\operatorname{diag}\bigl(z^{b\chi(j)}\bigr)B(z).
\]
The diagonal factor has Gram $I_k$, so the product has Gram $4abI_k$.
Every exponent in $[0,2ab)$ has a unique
expression $2bi+b\delta+j$ with $0\le i<a$, $\delta\in\{0,1\}$
and $0\le j<b$. The coefficient there is $A_iD_\delta B_j$, where
$D_\delta$ is the diagonal projection onto colour $\delta$.
A row of $A_i$ selects one intermediate index of
colour $\delta$. The corresponding row of $B_j$ supplies one sign
of each colour. Starting from a column of $B_j$ gives the same count
on the other axis. For example, with both inputs equal to the
two-by-two Hadamard matrix the product is
\[
 \begin{pmatrix}1+z&1-z\\1-z&1+z\end{pmatrix},
\]
of length two and width two.

For the second assertion take packets $V,W$ of lengths $a,b$, respectively,
and set $N=2a+b$. Choose a length-one packet $C$ of width $k$ with
the colouring of $V$. Put
\[
       E=C\operatorname{diag}\bigl(z^{(a+b)\chi(j)}\bigr)V(z),
       \qquad A=E\otimes I_l,\qquad B=I_k\otimes z^a W(z).
\]
The two intervals of $E$ are $[0,a)$ and $[a+b,N)$, and $E^*E=4aI_k$.
On either interval the intermediate-index argument just used gives
the required row and column supports of $E$. The middle interval
$[a,a+b)$ supports $B$. With $T^\#=z^{N-1}T^*$, take
\[
                  \begin{pmatrix}A&B\\-B^\#&A^\#\end{pmatrix}.
\]
The operators on distinct tensor factors commute, also after taking
adjoints. Hence the off-diagonal Gram block $A^*B-BA^*$ vanishes,
and both diagonal blocks are $(4a+2b)I_{kl}$. Reversal interchanges
the exterior intervals and preserves the middle interval. At each
time, only the diagonal blocks or only the off-diagonal blocks are
active. Colour the index $(u,i,j)$ by the sum modulo two of the
colours of $i$ and $j$, independently of the block index $u$. On the
exterior intervals the two signs have opposite $i$-colours, and on
the middle interval they have opposite $j$-colours. This applies to
columns as well as rows.
\end{proof}

We will often double a packet at its current width. This is the first
operation with a length-one packet, which is available at every width.
Every positive integer is also a packet length at some width. We have
lengths one and two, and the second operation sends $b$ to $b+2$.

\begin{lemma}\label{lem:spread}
A packet of length $a$ and width $k$ gives a real Hadamard matrix of
order $ka$.
\end{lemma}

\begin{proof}
On each colour class put the Walsh matrix of order $k/2$, a tensor
power of the two-by-two Hadamard matrix (with the order-one matrix
also allowed). Let $D$ be their direct sum. Each row of a coefficient
of $V$ selects one signed row from each Walsh block. Their supports
are disjoint and together fill the row, so every coefficient $H_i$
of $H(z)=V(z)D$ consists of signs. Also
$H^*H=2aD^{\mathsf T}D=kaI_k$. For the cyclic permutation matrix $S$ of order $a$,
the real matrix $\sum_{i=0}^{a-1} H_i\otimes S^i$ has Gram $kaI_{ka}$,
since $S^{\mathsf T}=S^{-1}$. The powers $S^i$ have disjoint supports
covering the whole $a\times a$ square, so all entries are signs.
\end{proof}

\section{Three smooth summands}

A product of $g$ packets of lengths $v_1,\ldots,v_g$ has length
$2^{g-1}v_1\cdots v_g$ at their common width. We first allow a packet
for $n$ to have length $2^e n$ and record the exponent $e$. We need
room for the $g-1$ doublings incurred by multiplication, but we will
later have to remove them. For a positive integer $n$, put
\[
                 E(n)=\max\{0,\lfloor(\log n)/16\rfloor-2\}.
\]
For an integer $t\ge1$, let $W(t)$ be the least $w$ such that every $1\le n<2^t$
has a packet of width $2^w$ and length $2^e n$ for some
$0\le e\le E(n)$. Write $F(t)$ for the corresponding least $w$
when the length must equal $n$. Both quantities are finite by
Lemma~\ref{lem:operations}. Direct sums let us use the same width
for different inputs.

Call a positive integer $y$-smooth if all its prime factors are at most
$y$, with $1$ included. For example, $60=2^2\cdot3\cdot5$ and every
power of $60$ are $5$-smooth. Even a large smooth summand can therefore
be built by multiplying packets for small factors, all at the same
width. We use the following consequence of Drappeau and
Shao's theorem. There are absolute constants $\kappa,M_0$ such that
every integer $n\ge M_0$ has a representation
\[
            n=u_1+u_2+u_3,\qquad u_i\ge1,\qquad
                u_i\text{ is }(\log n)^\kappa\text{-smooth}.
\]
To see the specialization, let $\Psi(n,y)$ count the $y$-smooth
positive integers up to $n$. With $k=1$, $s=3$, $x=n$ and
$y=(\log n)^\kappa$, their Theorem~2.4 gives the number of ordered
representations in the form
\[
       \frac{\Psi(n,y)^3}{n}
       \left(\beta_\infty\prod_p\beta_p+o(1)\right).
\]
Here $\beta_\infty$ is the real density and the $\beta_p$ are the
local densities at primes. Their saddle-point parameter $\alpha$
tends to $1-1/\kappa$. Choose $\kappa$ large enough that the theorem
applies and this limit exceeds $2/3$. Propositions~8.2 and~8.4
of~\cite{DS} then bound $\beta_\infty$ and $\prod_p\beta_p$ away from
zero, so the count is positive for every sufficiently large $n$.

\begin{lemma}\label{lem:pack}
For a sufficiently large absolute $C_0$, put
$B=\lceil C_0\log(2t)\rceil$. For all sufficiently large $t$,
\[
                         W(t)\le 3W(B)+2 .
\]
\end{lemma}

\begin{proof}
Let $n<2^t$ have $s$ bits. We may assume $s$ exceeds any fixed
threshold needed below. Once $t$ is large, all smaller $s$ satisfy
$s\le B$, and $W(B)$ already covers their targets.

Write $n$ as the sum of three smooth integers. We group small prime
factors so that the cost of multiplying their packets fits within
$E(n)$. In each summand $u$, list the primes with multiplicity and close a group whenever
its product reaches $2^{64}$. If a shorter group remains, merge it
into the preceding group, or keep it alone if it is the only group.
For $u=1$ take the single factor $1$. Each completed group crossed
the threshold with a prime at most $s^\kappa$. Even after merging a
short final group, each group product $v_i$ is below $2^{128}s^\kappa$.
Thus every $v_i$ has at most $B$ bits. If there are $g\ge2$ groups,
all of them have product at least $2^{64}$.

Use $W(B)$ to build lengths $2^{e_i}v_i$, with $e_i\le E(v_i)$.
When $g\ge2$, the group sizes ensure
$E(v_i)=\lfloor(\log v_i)/16\rfloor-2$. The product of their packets
has length $2^f u$ with
\[
 f=g-1+\sum_i e_i
       \le \lfloor(\log u)/16\rfloor-g-1
       \le E(n)-1 .
\]
When $g=1$, the bound $u<2^{128}s^\kappa$ gives
$f\le E(u)=O(1+\log s)$, whereas $E(n)\ge(s-1)/16-3$.
Thus $f\le E(n)-1$ for all sufficiently large $s$, also in this case.

At width $2^{W(B)}$ we may now double each summand packet up to
length $2^{E(n)-1}u_i$. Double the first once more. Starting at that
length, apply the $2a+b$ operation twice, using the other summands
as the two exterior lengths $a$. The result has length
\[
        2^{E(n)}u_1+2\bigl(2^{E(n)-1}u_2\bigr)
                     +2\bigl(2^{E(n)-1}u_3\bigr)=2^{E(n)}n .
\]
The exponent of the width is at most $W(B)+2(W(B)+1)=3W(B)+2$.
\end{proof}

\section{Recovering the exact length}

We will reduce the excess exponent in two steps. First we construct a
packet of length $2^e h$ whose excess $e$ is at most the logarithm of
the number of bits of $h$. Then an exact packet for a short remainder
will remove that last power of two.

\subsection{Matching the low binary digits}

The three-summand theorem already applies to $h$ itself once $h$ is
large enough. The difficulty is that the packets built from those
summands can have length $2^f h$ when we want length $h$. Suppose we
can build a smaller $P$ with the same last $R$ bits as $h$. Then
$h-P=2^R M$ for a positive integer $M$. Even a packet of length
$2^f M$ will do for the exterior part, provided $f<R$. We double it
until it has length $2^{R-1}M$. Inserting it around an exact packet
for $P$ would give $2\cdot2^{R-1}M+P=h$. The least positive residue of
$h$ modulo $2^R$ has the right digits, but building a packet for it
poses the same length problem on up to $R$ bits. Instead we build $P$
as a product. Each factor matches another block of digits and has an
exact packet at the same width. We then pay one doubling per multiplication.

Fix an odd $h$ of $s\le t$ bits. For $s<8$ we have $E(h)=0$, so
$W(t)$ already gives its exact length. For $s\ge8$ let $R$ be
the largest power of two at most $s/4$. Thus $s/8<R\le s/4$.
Start with $P=1$, matching $h$ modulo two. For $a=1,2,4,\ldots,R/2$,
suppose $P\equiv h\pmod{2^a}$. Take the least positive residue $z$
of $hP^{-1}$ modulo $2^{2a}$. If $z=1$, the next block of digits
already matches. Otherwise write
\[
              z=1+2^jQ,\qquad a\le j<2a,\qquad
              Q\text{ odd},\quad \log Q<2a-j\le a\le j .
\]
A packet for $Q$ supplied by $W(t)$ has excess at most $E(Q)\le j-1$.
Double its length to $2^{j-1}Q$, then insert it around a length-one
packet of width two. This gives $z$ exactly, with log-width at most
$W(t)+2$. Replace the ordinary integer $P$ by $Pz$. It now agrees
with $h$ modulo $2^{2a}$.

All the nontrivial factors $z$ can use the same width. Their ordinary
product is $P$, and their packet product has length $2^eP$. For a
nonempty list $e$ is one less than the number of factors. For the
empty list take $P=1$, $e=0$. There are at most $\log R$ stages, and
each multiplier at stage $a$ is less than $2^{2a}$. Since the endpoints
$2a$ sum to $2R-2$, we have
\[
         P\equiv h\pmod{2^R},\qquad \log P<2R\le s/2,
                          \qquad 0\le e\le\log R .
\]
Now $h\ge2^{s-1}$, so $M=(h-P)/2^R$ is a positive integer.
As $\log M<s<8R$, we have $E(M)\le R-1$. Use $W(t)$ for $M$,
double to length $2^{e+R-1}M$, and insert this packet around
the length $2^eP$. The new length is
\[
                       2^eP+2^{e+R}M=2^e h ,
\]
at log-width at most $(W(t)+2)+W(t)+1=2W(t)+3$.

For a small example, take $621=1+4\cdot155$. We can use convenient
block sizes here to see the arithmetic. A packet of length $2\cdot155$
would suffice, since inserting it around length one gives $621$. Match
the last four bits of $155$. The first multiplier is $3$, which matches $155$
modulo four. The next is $9$, since $3\cdot9\equiv155\pmod{16}$.
Their ordinary product is $27$ and their packet product has length
$54$. Now $155-27=16\cdot8$. Double a length-eight packet four times
to reach $128$. The two insertions now give $2\cdot128+54=310$
and $2\cdot310+1=621$.

\subsection{Removing the last power of two}

For an odd target $q<2^t$, put $K=1+\lceil\log t\rceil\le B$, with
$B$ as in Lemma~\ref{lem:pack}. Let $b$ be the least positive residue
of $q$ modulo $2^K$. It has an exact packet at width $2^{F(B)}$.
This settles $q=b$. Otherwise write $q-b=2^a h$ with $h$ odd and
$a\ge K$. The construction just given has length $2^e h$ with
$e\le\lceil\log t\rceil\le a-1$. Double up to length $2^{a-1}h$,
then insert it around $b$. The result has length exactly $q$.
For an even target $2^v q$ with $q$ odd, double the length-$q$ packet
$v$ times at unchanged width.
Together with Lemma~\ref{lem:pack}, this gives
\begin{equation}\label{eq:rec}
          W(t)\le 3W(B)+2,\qquad F(t)\le 2W(t)+F(B)+4 .
\end{equation}

To count the recursive steps, set $t_0=t$ and
$t_{i+1}=\lceil C_0\log(2t_i)\rceil$, stopping below a fixed large
constant. Choose $C_3>2C_0+2$. Whenever $t_i\le C_3 y$ and $y$
exceeds a sufficiently large fixed threshold,
\[
               t_{i+1}\le C_0\log(2C_3y)+1\le C_3\log y .
\]
Apply this inequality with $y=t,\log t,\log\log t,\ldots$ until $y$
reaches that threshold. Then $t_i$ is bounded. Taking the stopping
constant large enough, the depth $d$ is at most $\log^*t+O(1)$.
The first recurrence in~\eqref{eq:rec} gives $W(t_i)=O(3^{d-i})$
by backward induction. Summing the second over the same levels gives
\begin{equation}\label{eq:width}
                 F(t)\le F(t_d)+\sum_{i<d}(2W(t_i)+4)
                     =O(3^d)=O(3^{\log^*t}) .
\end{equation}
Taking $t=1+\lfloor\log q\rfloor$ gives an exact packet of length $q$.
Lemma~\ref{lem:spread} now gives Theorem~\ref{thm:orders}.

\section{Symmetric matrices}

\begin{corollary}\label{cor:symmetric}
As $q$ tends to infinity through the odd integers, there is a real
symmetric Hadamard matrix of order $2^e q$ with
\[
                       e\le 2^{O(3^{\log^* q})}.
\]
Symmetric Walsh doubling gives all larger exponents.
\end{corollary}

For a sign word $(w_0,\ldots,w_{a-1})$ write
$w(z)=\sum_{j=0}^{a-1}w_jz^j$. The coefficient of $z^t$ in $ww^*$
is its autocorrelation at shift $t$. To obtain a symmetric matrix,
take one row of the polynomial matrix $H(z)$ in Lemma~\ref{lem:spread}.
The entries of this row are $k$ sign words of length $a$, and
$\sum_w ww^*=ka$ because $HH^*=kaI_k$.
Group the words two at a time. They will occupy $k/2$ intervals of
length $a$ in the construction below. The sum over the whole row
supplies the required autocorrelation identity.
We place each interval and its reflection on a cycle using the circulant
construction described by Livinskyi~\cite[Chapter~3]{Livinskyi}.

\begin{lemma}\label{lem:symmetric}
Put $x=(q-1)/2>0$. Suppose that $x=\sum_{i=1}^s a_i$ and that for
each $i$ we have two sign words $u_i,v_i$ of length $a_i$ satisfying
\[
         \sum_{i=1}^s (u_i u_i^*+v_i v_i^*)=2x .
\]
There is a symmetric Hadamard matrix of order $2^e q$ with
\[
                         e\le\min(16s+1,\,8s+9).
\]
\end{lemma}

\begin{proof}
Partition $1,\ldots,x$ into consecutive intervals of lengths $a_i$.
Work in $\mathbb R[z]/(z^{2q}-1)$, identifying polynomials with
circulants and $^*$ with transpose. Place $u_i$ on its interval
as $U_i$, and $v_i$ on the reflection of that interval as $V_i$,
reading outwards from zero on both sides. Translation and reversal
preserve each word's autocorrelation. Form the circulants
\[
            U_i+V_i,\qquad z^q(U_i-V_i)\quad (1\le i\le s),
            \qquad 1,\quad z^q .
\]
Their supports partition the $2q$ positions, and each support is
invariant under $j\mapsto-j$. For each $i$, adding the Grams of
the two displayed matrices cancels the cross terms and gives
$2(U_iU_i^*+V_iV_i^*)$. The two singletons each contribute $I$, so
the full sum is $(4x+2)I=2qI$. For each circulant $C$ take its symmetric and
skew-symmetric parts $(C+C^*)/2$ and $(C-C^*)/2$. At each occupied
position exactly one part has a sign. List the nonzero symmetric
parts as $A_1,\ldots,A_p$ and the nonzero skew parts as
$B_1,\ldots,B_b$. The singletons are symmetric, hence $p\le2s+2$
and $b\le2s$. Also $b\ge1$, since at reflected positions the two
circulants from any interval have opposite relative signs.
Commutativity of circulants gives
$\sum A_i^2-\sum B_j^2=2qI$.

We need two families of symmetric sign matrices whose members
anticommute within each family and commute across the families.
For explicit coefficients, index three matrices $E,F,G$ by
$x,y\in\mathbb F_2^4$. The entry at $(x,y)$ is
$(-1)^{Q(x)+x^{\mathsf T}My+Q(y)}$. In the table write
$x=(a,b,c,d)^{\mathsf T}$.
\[
\begin{array}{c|c|c}
 &\text{rows of }M&Q(x)\\ \hline
 E&1000,\ 0100,\ 0010,\ 0001&0\\
 F&0011,\ 0111,\ 1100,\ 1101&b+ab+bd+cd\\
 G&1011,\ 0111,\ 1110,\ 1101&ab+ac+bd+cd
\end{array}
\]
The three matrices $M$ in the table are symmetric and invertible.
Character orthogonality gives $E^2=F^2=G^2=16I$. For clarity, the
entry at $(x,y)$ of a product of two table matrices, with data
$(M,Q)$ and $(N,P)$ respectively, is
\[
 (-1)^{Q(x)+P(y)}
 \sum_{z\in\mathbb F_2^4}(-1)^{Q(z)+P(z)+z^{\mathsf T}(Mx+Ny)}.
\]
Substitution from the three rows gives $EF=FE$, $EG=GE$ and $FG=-GF$.

In $p-1$ tensor slots take the $p$ words
$G^{\otimes i}\otimes F\otimes E^{\otimes(p-2-i)}$
for $0\le i\le p-2$, and $G^{\otimes(p-1)}$.
Two different words anticommute because $F$ meets $G$ in exactly
one slot. Build $b$ words the same way in a disjoint set of $b-1$
slots. Fill all unused slots with $E$, using the scalar $1$ for
an empty tensor product. This uses at most $4s$ slots.

We can also fit both families into $\lfloor p/2\rfloor+
\lfloor b/2\rfloor+1\le2s+2$ slots. The reason is that
two tensor words anticommute whenever $F$ meets $G$ an \emph{odd}
number of times. This is an odd cover of the edges of two disjoint
complete graphs by complete bipartite graphs~\cite[Theorem~12]{OddCovers}.
Here is an explicit choice of words. In each family reserve one
label, adding a spare label first if the family size is even. Pair
the remaining labels within each family. Use one slot per pair and
one final slot. A reserved label uses $G$ in the slots of its own
family and $E$ elsewhere.

Number the pairs. For $i\ne j$, put $c_{ij}=1$ if $i<j$ and
pairs $i,j$ belong to the same family, and put $c_{ij}=0$
otherwise. Label the members of pair $i$ by bits $u=0,1$. Each
gets $F$ in its own slot. In another slot $j$ it gets $G$ when
$u=c_{ji}$ and $E$ otherwise. Its final letter is $F$ for $u=0$
and $G$ for $u=1$. Two members of the same pair anticommute in
the final slot alone. For members $(i,u),(j,v)$ of different
pairs, only slots $i,j$ and the final slot can contribute. The
parities there sum to
$[v=c_{ij}]+[u=c_{ji}]+[u\ne v]\equiv c_{ij}+c_{ji}\pmod2$.
A reserved label anticommutes with each paired member of its own
family in that member's slot alone. The two reserved labels commute.
Discard any spare labels.

Choose the shorter construction and call its tensor matrices
$P_i,Q_j$. With $h$ slots their common order is $d=16^h$, and
each has square $dI$.
Now put $T=\sum A_i\otimes P_i+\sum B_j\otimes Q_j$.
The support partition makes $T$ a sign matrix. Within each family
the mixed terms of $TT^{\mathsf T}$ cancel by anticommutation. Across
families they cancel because $B_j^{\mathsf T}=-B_j$ and
$P_i Q_j=Q_j P_i$. Hence $TT^{\mathsf T}=2qdI$. Right multiplication
by $R\otimes I_d$, where $Re_j=e_{-j\bmod 2q}$, makes $T$ symmetric.
Indeed $R C^{\mathsf T}R=C$ for any circulant $C$, so $CR$ is
symmetric. The resulting matrix has order $2qd$, with exponent
$1+4h\le1+4\min(4s,2s+2)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:symmetric}]
Let $x=(q-1)/2>0$ have $t$ bits and put $k=2^{F(t)}$. Divide $x$ by
$k/2$, writing $x=(k/2)a+r$ with $0\le r<k/2$. If $a>0$, then
$a\le x$, so we have an exact packet of length $a$ at width $k$.
A row of the sign polynomial matrix in Lemma~\ref{lem:spread}
supplies $k/2$ pairs of words of length $a$ with total Laurent norm
$ka$. For each nonzero bit $2^j$ of $r$, add one binary Golay
pair of length $2^j$. Starting from $(1,1)$, a pair $(u,v)$ of
length $l$ gives the pair $(u+z^l v,u-z^l v)$ of length $2l$,
so all these lengths are available. When $a=0$ only the remainder
pairs are needed. The intervals have total length $x$ and the
words have total norm $2x$. Since $r<k/2$, the number of pairs
is at most $k/2+\log k-1$. Lemma~\ref{lem:symmetric} now gives
an exponent at most $4k+8\log k+1$.
The claim follows from~\eqref{eq:width}.
\end{proof}

\section{Inequivalent matrices in a short interval}

The order in Corollary~\ref{cor:gap} can also be chosen to support
many inequivalent matrices. Allow independent signed row and column
permutations and transposition, and write $K(n)$ for the number of
classes of real Hadamard matrices of order $n$.

\begin{corollary}
For some absolute $C_4$ and every sufficiently large $x$ there is an
order $n$ in $(x,x+2^{C_4 3^{\log^*x}}]$ such that, with natural logarithms,
\[
                     \log K(n)\ge \tfrac12 n\log n-O(n).
\]
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:gap} at $x/8$ and call the resulting order $4u$.
For large $x$ we have $u>2$.
Change row and column signs to make the first row and column all ones.
Delete them, take the remaining columns as points, and let the plus
signs in each row specify a block. Each block contains $2u-1$ of the
$4u-1$ points. Orthogonality gives $u-1$ common blocks for each pair
of points. This is a Hadamard design of order $u$. Conversely its
incidence table recovers the sign matrix by reinstating the border.

Merchant's Theorem~5.2~\cite{Merchant} gives at least
$(16u-2)!/(2^{10}u^3)$ nonisomorphic Hadamard designs of order $8u$
from the existence of one design of order $u>2$. They yield matrices
of order $n=32u$. For a given matrix, choose one row and one column
as its border. The sign changes that make this border positive give a
unique normalized matrix for that choice. Permuting the remaining
rows or columns just relabels the blocks or points. Thus each matrix
class, allowing transposition, gives at most $2n^2$ design
classes per matrix class. Since $16u-2=n/2-2$, Stirling's formula gives
$\log((16u-2)!)=\tfrac12 n\log n-O(n)$. The two polynomial divisors
contribute only $O(\log n)$ to the logarithm. Finally,
$0<n-x\le8\cdot 2^{C_1 3^{\log^*(x/8)}}\le 2^{C_4 3^{\log^*x}}$.
\end{proof}

\clearpage
\paragraph{Formal verification.}
The Lean proof in the
\href{https://github.com/sashakolpakov/butson_towers}{Butson Towers repository}
takes the three-summand theorem of Drappeau
and Shao as its analytic input. It constructs the packets and verifies
their signs and Gram matrices, then proves Theorem~\ref{thm:orders}
and Corollaries~\ref{cor:gap} and~\ref{cor:count} for real Hadamard
orders, including the bound for every fixed iterate of the logarithm.
It also proves Corollary~\ref{cor:symmetric}. The finite construction
in Lemma~\ref{lem:symmetric} uses the odd-cover theorem of Buchanan
et al., and the count of inequivalent matrices uses Merchant's design theorem.
The \href{https://github.com/sashakolpakov/butson_towers/blob/6e57f674312be145bea45dc99ca57f6bf7a66183/formal/SHORT_INTERVAL_VERIFICATION.md}{proof inventory at revision \texttt{6e57f67}}
lists the Lean declarations and their hypotheses. From the repository
root, run \texttt{./scripts/check\_formal.sh} to check the proofs and
\texttt{make paper-theory-intervals} to build the paper.

\end{document}